\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Exact Completions of Line and Oval Cliques in Generalized Paley Graphs},
 pdfsubject={Algebraic graph theory and finite geometry},
 pdfkeywords={Generalized Paley graph, maximal clique, finite field, cyclic code, Lean 4},
 pdflang={en},bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\newcommand{\bib}[1]{\item[\hypertarget{ref#1}{\hyperlink{cite#1}{[#1]}}]}
\newcommand{\repo}{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions}
\newcommand{\field}{\mathbb F}
\newcommand{\cl}{\mathcal C}

\newcommand{\eps}{\varepsilon}
\newcommand{\gs}{https://arxiv.org/pdf/2203.16081v3}
\newcommand{\talk}{https://sgoryainov.github.io/SUSTech_Conference_2022_Goryainov_slides.pdf}
\newcommand{\prob}{https://probxiv.com/problems/on-eigenfunctions-and-maximal-cliques-of-generalised-paley-graphs-of}
\begin{document}
\pdfbookmark[0]{Exact Completions of Line and Oval Cliques in Generalized Paley Graphs}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{18}{22}\selectfont Exact Completions of Line and Oval Cliques\\in Generalized Paley Graphs\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
In Problem~5 of his 2022 SUSTech talk, Goryainov asked how far the line and oval cliques in generalized Paley graphs of square order can be extended. For an odd prime power \(q=p^n\) and a divisor \(m>1\) of \(q+1\), put \(d=(q+1)/m\). Suppose \(d\ge3\). We prove that both constructions, with their prescribed extra point when \(d\) is even, are maximal exactly when \(d-1\) is not a power of \(p\). In the exceptional case each lies in a unique maximal clique, an affine copy of the subfield of order \((d-1)^2\). We determine all exterior points with the same neighbors on a line, even when the points are nonadjacent. This classification gives all additive periods of the neighbor set. The completion formulas also hold in characteristic two, where an exceptional plane of order two is already filled by the prescribed clique. We explain the relation to Hollmann's classification of linear stabilizers and give a direct polynomial proof formalized in Lean~4.
\end{abstract}

\section{How far can the two cliques grow?}

Start with a line whose points are pairwise adjacent. Choose a point off the line and keep only its neighbors on the line. These neighbors and the chosen point form a clique. In a second construction one takes equally spaced points on an oval. In each case there may be an obvious extra point, the conjugate of the chosen point in coordinates identifying the line with \(\field_q\), or the center of the oval. After adding it, can one add anything else?

This is the maximality question for the Type~I and Type~II cliques in Goryainov's 2022 \href{\talk\#page=50}{Problem~5}.\first{1} The two families were studied by Goryainov, Shalaginov and Yip\first{2} in the graph on \(\field_{q^2}\) where two distinct vertices are adjacent when their difference is an \(m\)-th power. Their two conjectures assume \(p\nmid m-1\). What happens for the excluded indices?

Consider the same \(27^2\) vertices with two choices of adjacency. For fourth powers each construction stops at seven points. For seventh powers it starts with five points and fills a plane of nine, as suggested by the subfield example in \href{\gs\#page=28}{Example~5.9} of their paper.\refn{2} Both indices satisfy \(3\mid m-1\). The distinguishing quantity is the number of neighbors on the line. It drops from six to three, a power of the characteristic.

The same test works at every odd prime power as soon as at least two neighbors lie on the line. When a prescribed clique can grow, we identify every vertex that can be added. All of them can be added at once.

\newpage
\Hd{The two constructions.}
Let \(q=p^n\), where \(p\) is prime and \(n\ge1\), and let \(m,d\) be positive integers with \(m\ge2\) and \(md=q+1\). Write
\[
 E=\field_{q^2},\quad L=\field_q,\quad
 H=\{y^m:y\in E\},\quad D=\{w\in E:w^d=1\},\quad t=d-1.
\]
The nonzero elements of \(H\) form a group of order \((q-1)d\) containing \(L^\times\). In particular \(H=-H\), and \(L\) is a clique in the graph \(\mathrm{GP}(q^2,m)\). Write
\[
 \cl(S)=\{z\in E:z-x\in H\text{ for every }x\in S\}.
\]
Since \(0\in H\), a clique \(S\) lies in \(\cl(S)\). If \(\cl(S)\) is a clique, it contains every clique through \(S\) and hence is its unique maximal completion.

For \(u\in E\setminus L\) define its \emph{trace} \(N(u)\) on the line and the line seed \(S_u\) by
\[
 N(u)=\{x\in L:x-u\in H\},\qquad S_u=N(u)\cup\{u\}.
\]
The oval seed is \(T_b=bD\), where \(b\ne0\) and \((-b^q)^d=b^d\). This condition on \(b\) makes the chords admissible. The set \(T_b\) lies on the norm circle \(zz^q=bb^q\) since \(w^q=w^{-1}\) on \(D\).

Put \(\eps=1\) if \((-1)^d=1\) in \(E\), and \(\eps=0\) otherwise. Use \(S_u^+\) and \(T_b^+\) for the seeds with \(u^q\) and \(0\), respectively, adjoined if \(\eps=1\) and unchanged if \(\eps=0\). Call the parameters \emph{exceptional} when \(t=p^j\) for some integer \(j\ge1\), and \emph{ordinary} otherwise.

\begin{theorem}[Exact completion]\label{thm:main}
Suppose \(d\ge3\), with no restriction on the characteristic. The two seeds are cliques of size \(d\). Their closed common neighborhoods are cliques, given by
\[
\begin{array}{@{}lccc@{}}
\toprule
 &\cl(S_u)&\cl(T_b)&\text{size}\\
\midrule
\text{ordinary}& S_u^+&T_b^+&d+\eps\\
\text{exceptional}&u+(u-u^q)F&bF&t^2\\
\bottomrule
\end{array}
\]
In the second row \(F=\field_{t^2}\subset E\), \(n/j\) is odd and at least three, and \(\eps=1\). The completions are unchanged if one starts with \(S_u^+\) and \(T_b^+\).
\end{theorem}

\begin{cor}[Problem 5, \(d\ge3\)]\label{cor:question}
For odd \(q\) and \(d\ge3\), the two prescribed cliques \(S_u^+\) and \(T_b^+\) are maximal exactly in the ordinary case. Otherwise exactly \(t^2-t-2\) further points can be added, all simultaneously.
\end{cor}

\begin{proof}
In the exceptional case \(t\ge3\), so \(t^2>d+1=t+2\). The conjugate is exterior and distinct from \(u\), and \(0\notin bD\). Thus each prescribed clique has \(d+1\) points in this case.
\end{proof}

In characteristic two with \(t=2\), the exceptional field has just four points. Then \(t^2=d+1\), so the prescribed extra point already completes the seed.

\newpage
\Hd{Scope of the question.}
\href{\talk\#page=50}{Problem~5} uses odd \(q\) and \(m\mid q+1\) (\href{\talk\#page=40}{slide 40}).\refn{1} We use the numbering of \href{\gs}{arXiv:2203.16081v3}.\refn{2} Choose \(\alpha\ne0\) with \(\alpha^q=-\alpha\), for instance \(u-u^q\). The four constructions take the following form.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Construction}&\text{Prescribed clique}&\text{Range}\\
\midrule
\text{Proposition 4.6}& S_\alpha^+ &\text{all }d\\
\text{Proposition 4.7}& \alpha S_{1/\alpha}^+ & d\text{ even}\\
\text{Proposition 4.10}&T_1^+ &d\text{ even}\\
\text{Proposition 4.13}&T_\alpha^+ &\text{all }d\\
\bottomrule
\end{array}
\]
For even \(d\), multiplication by \(\alpha\) preserves adjacency since \((\alpha^q)^d=\alpha^d\), by the power test below. It takes \(L\) to \(\alpha L\) and the two exterior points to \(\pm1\). Also, \(d\) is even precisely when \(m\mid(q+1)/2\). If \(p\nmid m-1\) then \(p\nmid d-1\), since \(md\equiv1\pmod p\). Thus for \(d\ge3\) Corollary~\ref{cor:question} gives \href{\gs\#page=19}{Conjecture 4.9} and \href{\gs\#page=20}{Conjecture 4.14}. Section~\ref{sec:small} treats \(d=1,2\).

\Hd{Earlier work.}
For \(m=2\), Baker, Ebert, Hemmeter and Woldar\first{3} proved maximality of the line construction. Goryainov, Kabanov, Shalaginov and Valyuzhenich\first{4} constructed the oval examples. Goryainov, Masley and Shalaginov\first{5} related line and oval cliques. Goryainov's slide~50 already points out that local inversion transfers maximality in the generalized graphs as well.\refn{1} We use this correspondence to transport the entire completion.

For \(d\ge3\) and \(p\nmid m-1\), Goryainov, Shalaginov and Yip\refn{2} bounded the size of a line completion by \(d-1+\gcd(q-1,d-2)\) using affine symmetries of \(N(u)\) (Theorem~5.3). Their Example~5.9 exhibits a subfield completion for \(q=t^3\). Martin and Yip\first{6} proved line maximality for odd \(q>10m^4/(m-1)^2\), \(m\ge3\). Brouwer, Goryainov, Shalaginov and Yip\first{7} proved uniqueness for line seeds in all Desarguesian nets. Here the net consists of the translates of the \(d\) one-dimensional \(L\)-subspaces in \(H\).

An earlier model-generated argument on ProbXiv\first{8} treats Conjecture~4.9 by studying a fractional linear stabilizer. That proof compares the first two interior coefficients of a degree-\(d\) polynomial, using \(\binom d2\ne0\) in \(E\). Together with the local correspondence it also gives the restricted oval conclusion. We claim no priority for these restricted cases. The distinction in Theorem~\ref{thm:main} concerns the whole range, including \(p\mid m-1\). Its algebraic basis is closely related to work of Hollmann on cyclic codes, as we explain in Section~\ref{sec:comparison}.

Our proof first determines all \(v\) with \(N(v)=N(u)\) before asking whether \(v\) is adjacent to \(u\). A derivative isolates one translate of a power polynomial. Even when \(\binom d2\) vanishes, a single pair of surviving interior coefficients at degree \(d-1\) suffices unless \(d-1\) is a power of \(p\). In that remaining case the same calculation locates every candidate in a subplane.

\newpage
\section{Recovering a point from its trace}\label{sec:trace}

For all \(d\ge1\) the basic power test, valid also at zero, is
\begin{equation}\label{eq:power}
 z\in H\quad\Longleftrightarrow\quad z^d=(z^q)^d .
\end{equation}
Indeed, for \(z\ne0\) the right side says \(z^{(q-1)d}=1\), and \(E^\times\) is cyclic. Also \(|D|=d\). For the remainder of this section take \(d\ge3\). Write \(\lambda=u-u^q\), so \(\lambda^q=-\lambda\).

\begin{lemma}[Trace coordinates]\label{lem:coords}
The maps below are inverse bijections between \(N(u)\) and \(D\setminus\{1\}\).
\[
 x\longmapsto \frac{x-u^q}{x-u}, \qquad
 w\longmapsto u+\frac{\lambda}{w-1}.
\]
In particular \(|N(u)|=t\).
\end{lemma}
\begin{proof}
For \(x\in L\), the first ratio has \(d\)-th power one exactly when \(x-u\in H\), by \eqref{eq:power}. It cannot equal one. Conversely \(w^q=w^{-1}\) gives
\[
 \left(u+\frac{\lambda}{w-1}\right)^q
 =u^q+\frac{\lambda w}{w-1}=u+\frac{\lambda}{w-1}.
\]
Solving \(w=(x-u^q)/(x-u)\) for \(x\) gives the second map.
\end{proof}

The distinction between powers of the characteristic and other exponents also occurs in Kontogeorgis's calculation for Fermat forms.\first{9} We use it here with two translates of a single variable.

\begin{lemma}[Two translates]\label{lem:poly}
Over a field of characteristic \(p\), let \(d=t+1\), \(t\ge2\), \(p\nmid d\), and \(A\ne B\). If the equations
\[
 (X+A)^d=(X+B)^d,\qquad (X+1)^d=X^d
\]
have \(t\) distinct common solutions, then \(A^t=1-B\). If \(t\) is not a power of \(p\), then \(1-B\) is either zero or one.
\end{lemma}

\begin{proof}
The coefficients of \(X^d\) and \(X^{d-1}\) cancel on taking the difference between the two sides of
\begin{equation}\label{eq:twot}
 (X+A)^d-(X+B)^d=(A-B)\big((X+1)^d-X^d\big).
\end{equation}
That difference has degree at most \(t-1\) and vanishes at \(t\) points, proving the identity. Subtract \((X+B)/d\) times its derivative from \eqref{eq:twot} and divide by \(A-B\). This leaves
\begin{equation}\label{eq:one}
 (X+A)^t=(1-B)(X+1)^t+B X^t.
\end{equation}
The constant coefficient gives \(A^t=1-B\).

If \(t=p^i h\) with \(p\nmid h\) and \(h>1\), put \(s=p^i\). The coefficient of \(X^s\) in \((1+X^s)^h=(1+X)^t\) is nonzero, as is the coefficient of \(X^{t-s}\). Comparing these terms in \eqref{eq:one} gives \(A^{t-s}=A^s=1-B\), also when \(s=t-s\). Hence \((1-B)^2=A^t=1-B\).
\end{proof}

\newpage
\begin{theorem}[Equal traces]\label{thm:fiber}
For \(u,v\in E\setminus L\), without any adjacency condition,
\[
 N(u)=N(v)\quad\Longleftrightarrow\quad
 \begin{cases}
 v\in\{u,u^q\}&\text{in the ordinary case},\\
 v\in u+\lambda F&\text{in the exceptional case}.
 \end{cases}
\]
In the exceptional case \(P=u+\lambda F\) is a clique and \(P\cap L=N(u)\).
\end{theorem}

\begin{proof}
Suppose \(N(u)\subseteq N(v)\), which suffices by Lemma~\ref{lem:coords}. Put
\[
 A=\frac{u-v}{\lambda},\qquad B=\frac{u-v^q}{\lambda}.
\]
Then \(A\ne B\) and \(A^q=1-B\). Each \(x\in N(u)\) supplies a common solution \(X=(x-u)/\lambda\) in Lemma~\ref{lem:poly}. Indeed \(X+A=(x-v)/\lambda\) and \(X+B=(x-v^q)/\lambda\), and similarly \(X+1=(x-u^q)/\lambda\). Apply \eqref{eq:power} twice. Since \(d\mid q+1\), we have \(p\nmid d\), so
\[
 A^t=1-B=A^q.
\]
In the ordinary case \(A^q\in\{0,1\}\), whence \(A\in\{0,1\}\) and \(v=u\) or \(u^q\). Conversely, conjugation fixes every element of \(L\) and preserves \(H\), so \(N(u^q)=N(u)\), as observed in \href{\gs\#page=24}{Lemma~5.2} of Goryainov, Shalaginov and Yip.\refn{2}

Now let \(t=p^j\). Write \(n=aj+r\), \(0\le r<j\). Modulo \(t+1\) we have
\[
 -1\equiv p^n\equiv(-1)^a p^r .
\]
Since \(1\le p^r<t\), the congruence forces \(r=0\) and \(a\) odd. Also \(a\ne1\), since \(m>1\). Thus \(F=\field_{t^2}\) exists in \(E\) and \(z^q=z^t\) on \(F\). We have
\[
 A^{t^2}=(A^q)^t=(A^t)^q=A^{q^2}=A.
\]
This puts \(A\) in \(F\) and \(v=u-\lambda A\) in \(P\). The term plane is literal here. Since \(L\cap F=\field_t\), a basis of \(F\) over \(\field_t\) is also a basis of \(E\) over \(L\).

For the converse, \(z^d=z^{t+1}\in\field_t\subset L\) for \(z\in F\), so \eqref{eq:power} gives \(F\subseteq H\). Here \((-1)^d=1\), also in characteristic two. As \(\lambda^q=-\lambda\), we have \(\lambda\in H\). Consequently \(P\) is a clique. Since \(d=t+1\) divides \(t^2-1\), we have \(D\subset F\). The inverse map in Lemma~\ref{lem:coords} gives \(N(u)\subset P\). Every point of \(P\cap L\) sees \(u\), proving equality with \(N(u)\). Finally each \(v\in P\setminus L\) sees all of \(N(u)\), so its trace is the same.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for the line]
The points of \(\cl(S_u)\) in \(L\) are exactly \(N(u)\). An exterior point must have the same trace as \(u\) and differ from it by an element of \(H\). In the ordinary case the only possible addition is \(u^q\), and \eqref{eq:power} gives \(\lambda\in H\) exactly when \(\eps=1\). In the exceptional case Theorem~\ref{thm:fiber} gives precisely \(P\). Both answers are cliques, so starting with the prescribed extra point leaves the completion unchanged.
\end{proof}

\newpage
\section{From a line to an oval}\label{sec:oval}

The correspondences in \href{\gs\#page=21}{Section~4.5} of Goryainov, Shalaginov and Yip\refn{2} need not preserve adjacency on the whole graph. Maximality only requires an isomorphism on a closed neighborhood.\refn{1}\refn{7} Here is the map with both centers specified.

\begin{lemma}[Local inversion]\label{lem:turn}
With \(\rho=b\lambda\), define
\[
 \phi(z)=b+\frac{\rho}{z-u}\quad(z\ne u),\qquad \phi(u)=b.
\]
The restriction to \(u+H\) is an isomorphism onto the induced graph on \(b+H\), carrying \(S_u\) to \(T_b\). The global map satisfies \(\phi(u^q)=0\), even when \(\eps=0\) and these points are outside the respective neighborhoods.
\end{lemma}
\begin{proof}
The orientation condition on \(b\) gives
\(
 (\rho^q)^d=(-b^q)^d\lambda^d=\rho^d
\),
so \(\rho\in H^\times=H\setminus\{0\}\). For \(z\ne u\), membership of \(z-u\) in \(H^\times\) is therefore equivalent to that of \(\phi(z)-b\). For two distinct points \(z,w\) in \(u+H\) different from \(u\), use
\[
 \phi(z)-\phi(w)=\frac{\rho(w-z)}{(z-u)(w-u)}.
\]
The multiplier of \(w-z\) belongs to \(H^\times\). The inverse sends \(y\ne b\) to \(u+\rho/(y-b)\) and \(b\) to \(u\). Finally \(\phi(x)=b(x-u^q)/(x-u)\) for \(x\in N(u)\), so the last assertions follow from Lemma~\ref{lem:coords} and direct substitution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for the oval]
Any common neighbor of \(S_u\) belongs to \(u+H\), and likewise for \(T_b\) and \(b+H\). Thus \(\cl(T_b)=\phi(\cl(S_u))\). This proves the ordinary case. In the exceptional case
\[
 \phi(u+\lambda z)=b(1+z^{-1})\quad (z\in F^\times).
\]
The right side runs through \(bF\setminus\{b\}\). The pole gives the missing point \(b\). The sizes and the assertion about \(T_b^+\) follow as well.
\end{proof}

\subsection{One or two directions}\label{sec:small}

\begin{prop}\label{prop:small}
For odd \(q\), the prescribed cliques \(S_u^+,T_b^+\) at \(d=1\) are singletons, each completed by a translate of \(L\). At \(d=2\) they are triples, each completed by a line of size \(q\). The triples are maximal precisely at \(q=3\).
\end{prop}
\begin{proof}
For \(d=1\), \eqref{eq:power} gives \(H=L\). For \(d=2\) it gives \(z^q=\pm z\) on \(H\). For \(x\in L\), the equation \((x-u)^2=(x-u^q)^2\) forces \(x=h=(u+u^q)/2\), and this point works. Thus \(S_u^+=\{h,h+r,h-r\}\) with \(r=u-h\in H^\times\). For \(T_b^+\) take \(h=0\) and \(r=b\), since \(D=\{1,-1\}\) and \eqref{eq:power} gives \(b\in H^\times\). Translate by \(-h\) and divide by \(r\). A common neighbor \(z\) of \(0,1\) satisfies
\(z^2=(z^q)^2\) and \((z-1)^2=(z^q-1)^2\). Subtraction gives \(z=z^q\), and all of \(L\) works.
\end{proof}

\newpage
\section{Recognizing the configurations}\label{sec:uses}

There are two ways to use the classification without being given the original construction. One can inspect a large section of a clique, or test the behavior of a single trace under translation. Throughout this section \(d\ge3\).

\begin{prop}[Sharp sections]\label{prop:section}
Let \(K\) be a maximal clique.
\begin{enumerate}
\item If \(u\in K\setminus L\), then \(|K\cap L|\le t\). Equality forces \(K=\cl(S_u)\).
\item On a norm circle \(Z_c=\{z:zz^q=c\}\), \(c\in L^\times\), any section \(K\cap Z_c\) with at least three points lies in a single oriented orbit \(bD\). In particular \(|K\cap Z_c|\le d\), and equality forces \(K=\cl(T_b)\).
\end{enumerate}
\end{prop}
\begin{proof}
The first assertion follows from \(K\cap L\subseteq N(u)\) and Lemma~\ref{lem:coords}. At equality \(K\) contains \(S_u\), so Theorem~\ref{thm:main} applies.

For distinct \(x,y\in K\cap Z_c\), the identity
\[
 xy(x-y)^q=-c(x-y)
\]
gives \(x^d y^d=(-c)^d\) by \eqref{eq:power}. Fix \(b\) in the section. For any other \(x\), choose a third point \(y\) and compare the chords \(xy\) and \(by\). Then \(x^d=b^d\), placing the section in \(bD\). Substituting back gives \(b^{2d}=(-bb^q)^d\), the required orientation. At equality the whole orbit lies in \(K\), as claimed.
\end{proof}

For the original ovals, compare Theorems~4.1 and 4.12 of Goryainov, Shalaginov and Yip.\refn{2} Translation gives the same conclusion for shifted circles. A line \(a+rL\), \(r\in H^\times\), reduces to \(L\) by \(z\mapsto(z-a)/r\), so the conjugate relative to this line is \(a+r((u-a)/r)^q\).

\begin{cor}[Multiplicity and additive periods]\label{cor:periods}
Exactly two exterior points realize each trace in the ordinary case, and exactly \(t(t-1)\) in the exceptional case. For any \(x\in N(u)\) the group of periods \(\{c\in L:N(u)+c=N(u)\}\) equals
\[
\begin{cases}
 L\cap\{0,u^q-u\}&\text{in the ordinary case},\\
 N(u)-x &\text{in the exceptional case}.
\end{cases}
\]
In particular, for odd \(q\) a nonzero period exists exactly in the exceptional case.
\end{cor}
\begin{proof}
Count the exterior points in Theorem~\ref{thm:fiber}, subtracting the \(t\) points on \(L\) in the plane case. For \(c\in L\), \(N(u)+c=N(u+c)\). In the ordinary case use Theorem~\ref{thm:fiber} and note that the nonzero difference \(u^q-u\) is negated by conjugation. In the exceptional case \(u+c\in P\) exactly when \(x+c\in P\), as \(u,x\in P\) and \(P\) is a coset of \(\lambda F\). Use \(P\cap L=N(u)\).
\end{proof}

This gives an exact test for the additive obstruction studied in \href{\gs\#page=27}{Section~5.2} of Goryainov, Shalaginov and Yip.\refn{2} A nonzero period \(c\) is equivalent to \(N(u)\) being a union of cosets of \(c\field_p\).

\newpage
\section{Connections with earlier classifications}\label{sec:comparison}

\Hd{Linear stabilizers.}
Again let \(d\ge3\). For \(u,v\notin L\), let \(A\) be the \(L\)-linear map carrying the basis \(1,u\) of \(E\) to \(1,v\). Then
\begin{equation}\label{eq:bridge}
 N(u)=N(v)\quad\Longleftrightarrow\quad A(H^\times)=H^\times .
\end{equation}
Indeed, \(A\) fixes \(L\) pointwise. Every other vector has the form \(a(x-u)\) for \(a\in L^\times\), \(x\in L\), and its image is \(a(x-v)\). Multiplication by \(a\) preserves membership in \(H^\times\).

For \(s_0=(q-1)d\) we have \(\operatorname{ord}_{s_0}(q)=2\) and \(s_0/\gcd(s_0,q-1)=d\). Hollmann's degree-two classification\first{10}\first{11} thus gives the ordinary case of Theorem~\ref{thm:fiber}. Indeed, the equally spaced case of \href{https://arxiv.org/pdf/2202.07917\#page=5}{Theorem~8.1} has \(d=2\), the primitive case has \(d=q+1\), and the lifted primitive case has \(d=p^j+1\) with \(p^j\ge3\) and \(n/j\) odd. In all other cases the stabilizers are standard, of the form \(z\mapsto cz\) or \(z\mapsto cz^q\), and fixing \(1\) gives \(c=1\). See also Corollary~6.1 of Feng, Hollmann, Li and Xiang.\first{12}

In the exceptional case put \(K=\field_t=L\cap F\). Counting gives \(H^\times=L^\times F^\times\), since \(F^\times\subset H^\times\) and the product has order \((q-1)(t^2-1)/(t-1)=s_0\). For \(\eta\in F\setminus K\), write \(A\eta=a+b\eta\), with \(a,b\in L\) and \(b\ne0\). If \(A\) preserves \(H^\times\), the images of \(\eta\) and \(1+\eta\) lie in \(L^\times F^\times\). In the \(K\)-basis \(1,\eta\) of \(F\) this gives \(a/b,(1+a)/b\in K\), forcing \(a,b\in K\). Conversely these choices preserve \(F\) and \(H^\times\). Writing \(u=h+r\eta\), \(h\in L,\ r\in L^\times\), the images of \(u\) thus fill the exterior part of \(h+rF=u+\lambda F\), since \(\lambda=r(\eta-\eta^t)\). When \(t=2\) there are just two such points, so the exceptional geometry still gives only standard maps.

\Hd{A size argument from nets.}
One can recover the possible completion sizes without classifying traces. By \href{https://arxiv.org/pdf/2503.09914v2\#page=7}{Proposition~2.5} of Brouwer et al.,\refn{7} the line completion has size \(d-1+hs\), where \(s\) is a power of \(p\) (possibly \(1\)), \(s\mid d-1\), \(h\mid d-2\) and \(h\mid s-1\), with \(h>0\). The required range \(2<d<q-1\) follows from \(3\le d\le(q+1)/2\). By Lemma~\ref{lem:turn} the oval completion has the same size. Multiplication by \(D\subset H^\times\) preserves it and acts freely off zero. The center belongs to \(\cl(T_b)\) precisely when \(b\in H\), equivalent by \eqref{eq:power} and the orientation condition to \(\eps=1\). Consequently
\[
 d-1+hs=|\cl(T_b)|\equiv\eps\pmod d,
 \qquad hs\equiv 1+\eps\pmod d.
\]

If \(s=1\), then \(h=1+\eps\). Otherwise write \(d=ks+1\). Multiplying the last congruence by \(k\) and using \(ks\equiv-1\pmod d\) gives
\[
 d\mid h+k(1+\eps),\qquad 0<h+k(1+\eps)\le s-1+2k\le d,
\]
where the last inequality is \((s-2)(k-1)\ge0\). Equality forces \(\eps=1\), \(h=s-1\) and either \(s=2\) or \(k=1\). For \(s=2\) this gives only the prescribed extra point. Thus any further extension requires \(s=d-1\), giving size \(s^2\). The field clique realizes this size in the exceptional case.

\newpage
\section*{Formal proof index}
\pdfbookmark[1]{Formal proof index}{index}

The \href{\repo}{companion repository} includes the two original Goldbach modules and the supplements for this paper. Each link below points to a fixed revision and line range. In Lean, \texttt{block} denotes the trace and \texttt{Completion} records the sizes, inclusion, clique property and both directions of the closed-neighborhood formula.

\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean source\\
\midrule
Definitions and full statement & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L162-L214}{hypotheses}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L846-L880}{joint theorem}\\
Theorem~\ref{thm:main}, line & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L637-L703}{completion}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper/Small.lean\#L13-L18}{uniqueness}\\
Theorem~\ref{thm:main}, oval & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L788-L838}{completion}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L498-L516}{plane image}\\
Corollary~\ref{cor:question} & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L13-L73}{both criteria}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper/Constructions.lean\#L45-L124}{four constructions}\\
Number of additions & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L275-L309}{general formula}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L311-L327}{line}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L329-L348}{oval}\\
Power test and orientation & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L1167-L1197}{power test}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L290-L297}{conjugate}\\
Lemma~\ref{lem:coords} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L238-L255}{root count}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L332-L387}{coordinates}\\
Lemma~\ref{lem:poly} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L54-L92}{comparison and derivative}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L96-L149}{rigidity}\\
Theorem~\ref{thm:fiber} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L409-L479}{necessary condition}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L609-L628}{equivalence}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L130-L134}{section}\\
Exceptional field & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L803-L830}{odd period}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L77-L96}{field action}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L523-L589}{plane}\\
Subfield inputs & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L873-L898}{field size}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/80052c0a4038500b0136f37ac04a6091349441b3/lean/Conjectures/ArxivProblems/GeneralizedPaleyStability.lean\#L1257-L1279}{subfield alternative}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L362-L372}{direct proof}\\
Lemma~\ref{lem:turn} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L314-L324}{inverse}\quad \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/15bcc5ed104d4e2b87aa1066815a7aea3f801b28/lean/Conjectures/ArxivProblems/CyclotomicCliqueCompletion.lean\#L725-L773}{transport}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L351-L358}{local isomorphism}\\
Proposition~\ref{prop:small} & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper/Small.lean\#L23-L51}{one direction}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper/Small.lean\#L54-L122}{two directions}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L425-L480}{midpoint}\\
Proposition~\ref{prop:section} & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L218-L227}{line}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L229-L273}{circle}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper/Small.lean\#L13-L18}{uniqueness}\\
Corollary~\ref{cor:periods} & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L130-L166}{multiplicity}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L168-L214}{periods}\\
Equation~\eqref{eq:bridge} & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L100-L127}{membership table}\\
Net argument and audit & \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Paper.lean\#L378-L423}{arithmetic}\quad \href{https://github.com/CARL-JOSEPH-LEE/paley-clique-completions/blob/78542c6974d077062f537a4abbf0e64570f8b916/Audit.lean\#L1-L53}{axiom audit}\\
\bottomrule
\end{tabular}
\end{center}

The Goldbach proof detects the odd period using \(D\), then obtains the field clique from \href{https://hexagonmath.org/pdf/2612.12694v1\#page=4}{Theorem~2.1} of our earlier paper\first{13} (threshold \(2d-2\) in the present notation). Here the starting data are the prescribed sections, with no size hypothesis. The supplement also checks the direct field calculation in Theorem~\ref{thm:fiber}. The external classifications in Section~\ref{sec:comparison} are not dependencies of the proof.

Run \texttt{lake build} and \mbox{\texttt{lake env lean Audit.lean}} with the pinned Lean 4.36.0 toolchain. The audit checks all five project modules and permits only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\Hd{Acknowledgments.}
I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for the research and verification platform, Sergey Goryainov for making his problem list available, and the Lean and Mathlib contributors for the formalization tools.

\Hd{Use of artificial intelligence.}
OpenAI's Codex, including GPT-6.3 Astra for the original Goldbach proof, carried out most of the mathematical research, formalization, literature search and writing. Additional AI agents reviewed the arguments and exposition. The author takes responsibility for the manuscript.

\newpage
\section*{References}
\pdfbookmark[1]{References}{refs}
\begingroup
\small
\begin{list}{}{\setlength{\labelwidth}{2.1em}\setlength{\leftmargin}{2.75em}
\setlength{\labelsep}{.65em}\setlength{\itemsep}{.65em}\setlength{\parsep}{0pt}}

\bib{1} S.~Goryainov, \href{\talk}{On maximal cliques in Paley graphs of square order}, talk at Southern University of Science and Technology, 12 November 2022. See \href{\talk\#page=50}{Problem~5, slide~50}.

\bib{2} S.~Goryainov, L.~Shalaginov and C.~H.~Yip,
\href{https://doi.org/10.1016/j.ffa.2022.102150}{On eigenfunctions and maximal cliques of generalised Paley graphs of square order}, Finite Fields Appl. \textbf{87} (2023), 102150.
\href{\gs}{arXiv:2203.16081v3}, Sections~4--5.

\bib{3} R.~D.~Baker, G.~L.~Ebert, J.~Hemmeter and A.~Woldar,
\href{https://doi.org/10.1016/S0378-3758(96)00006-7}{Maximal cliques in the Paley graph of square order}, J. Statist. Plann. Inference \textbf{56} (1996), 33--38.

\bib{4} S.~Goryainov, V.~V.~Kabanov, L.~Shalaginov and A.~Valyuzhenich,
\href{https://doi.org/10.1016/j.ffa.2018.05.001}{On eigenfunctions and maximal cliques of Paley graphs of square order}, Finite Fields Appl. \textbf{52} (2018), 361--369.

\bib{5} S.~Goryainov, A.~Masley and L.~Shalaginov,
\href{https://doi.org/10.1016/j.disc.2022.112853}{On a correspondence between maximal cliques in Paley graphs of square order}, Discrete Math. \textbf{345} (2022), 112853.

\bib{6} G.~Martin and C.~H.~Yip,
\href{https://doi.org/10.1090/proc/17035}{Distribution of power residues over shifted subfields and maximal cliques in generalized Paley graphs}, Proc. Amer. Math. Soc. \textbf{153} (2025), 109--124. \href{https://arxiv.org/pdf/2403.04312v2\#page=4}{Theorem~1.5}.

\bib{7} A.~E.~Brouwer, S.~Goryainov, L.~Shalaginov and C.~H.~Yip,
\href{https://doi.org/10.1007/s10623-026-01850-w}{Cliques in Paley graphs of square order and in Peisert graphs}, Des. Codes Cryptogr. \textbf{94} (2026), article~101. \href{https://arxiv.org/pdf/2503.09914v2\#page=5}{Theorem~2.1}.

\bib{8} ProbXiv, \href{\prob}{entry on the line constructions in Conjecture~4.9 of [2]}, comment~1, 17 August 2026. Model-generated argument attributed to GPT-5.5 xhigh. No individual author identified.

\bib{9} A.~Kontogeorgis,
\href{https://doi.org/10.1007/s002290100233}{Automorphisms of Fermat-like varieties}, Manuscripta Math. \textbf{107} (2002), 187--205. \href{https://users.math.uoc.gr/~kontogar/aut2000.pdf\#page=6}{Section~3.1, Example~1}.

\bib{10} H.~D.~L.~Hollmann,
\href{https://arxiv.org/abs/0807.0595}{Nonstandard linear recurring sequence subgroups in finite fields and automorphisms of cyclic codes}, arXiv:0807.0595 (2008). \href{https://arxiv.org/pdf/0807.0595v1\#page=26}{Theorems~7.5--7.6}.

\bib{11} H.~D.~L.~Hollmann,
\href{https://doi.org/10.1109/ISIT50566.2022.9834653}{Non-standard linear recurring sequence subgroups and automorphisms of irreducible cyclic codes}, Proc. IEEE Int. Symp. Information Theory (2022), 1981--1986. \href{https://arxiv.org/pdf/2202.07917\#page=5}{Theorem~8.1}.

\bib{12} T.~Feng, H.~D.~L.~Hollmann, W.~Li and Q.~Xiang,
\href{https://doi.org/10.1112/jlms.70807}{The permutation automorphism groups of irreducible cyclic codes}, J. Lond. Math. Soc. \textbf{114} (2026), e70807. \href{https://arxiv.org/pdf/2603.01904v2\#page=31}{Corollary~6.1}.

\bib{13} Z.~Li,
\href{https://hexagonmath.org/2612.12694v1}{Clique Densities and Eigenfunction Supports in Paley Graphs}, Hexagon 2612.12694v1 (2026).

\end{list}
\endgroup
\end{document}